\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Om}{\Omega}
\newcommand{\E}{\mathbb E}

\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}

\hypersetup{pdfauthor={Christopher D. Long},pdftitle={The optimal exponential tail of a deterministic Bernoulli factory}}
\title{The optimal exponential tail of a deterministic Bernoulli factory}
\author{Christopher D. Long}
\date{11 December 2026}
\hypersetup{allcolors=blue!50!black}
\begin{document}
\maketitle
\begin{abstract}
On a nondegenerate compact interval of biases the optimal uniform tail exponent has a complex continuation criterion. Two restrictions on the type of a stopping word enter the criterion. Its multiplicity cannot exceed the binomial coefficient, and even one word cannot cost more than the remaining tail budget. The second restriction can force integer Taylor data at one or both endpoints. The proof constructs nested integer Bernstein bounds using a Cauchy integral with a different monomial at each point of the contour.
\end{abstract}

\section{The criterion}
Nacu and Peres \cite[Theorem~2]{NP} characterized the existence of fast simulation on a compact interior interval by real analyticity. We ask how fast the tail can decay when the only source of randomness is the input. A deterministic tree can leave a word undecided only if the tail budget can pay for that entire word. This restriction explains the arithmetic condition in the theorem below. Finite trees correspond to the coin-flipping polynomials studied by W\"astlund \cite{W}.

Fix $I=[a,b]$ with $0<a<b<1$ and $f:I\to(0,1)$. A deterministic factory is a binary decision tree fed independent Bernoulli$(p)$ bits, with no other randomness. It stops almost surely on $I$, and returns one with probability $f(p)$. Trees need not have a finite description. Define
\[
 c_*=\sup_T\liminf_{n\to\infty} -\frac1n\log\sup_{p\in I}\Pr_p(T>n).
\]
Take the supremum in $[0,\infty]$, with $-\log0=\infty$. Assume a factory exists when interpreting $e^{-c_*}$ as an optimal rate. We use natural logarithms. Put
\begin{align*}
 H(x)&=-x\log x-(1-x)\log(1-x),\\
 L(x)&=\min_{p\in I}[-x\log p-(1-x)\log(1-p)],\qquad D(x)=L(x)-H(x),\\
 C&=\max_{0\le x\le1} L(x)=-\log\max_{p\in I}\min(p,1-p).
\end{align*}
Thus $L$ is $H$ on $I$, extended along its two tangent lines outside $I$. For $0<c<C$ let
\begin{align*}
 S_c&=\{x\in[0,1]: L(x)\ge c\},\qquad w_c(x)=\min\{H(x),L(x)-c\},\\
 G_c(z)&=\max_{x\in S_c} e^{w_c(x)} |z|^x|1-z|^{1-x},\qquad
 \Om_c=\{z\in\mathbb C:G_c(z)<1\}.
\end{align*}
Use the usual continuous conventions for entropy and $0^0=1$. In the definition of $c_*$ the supremum of an empty family is taken as zero. We may omit the two exceptional parameters $L(0),L(1)$ in all suprema below. Call all other parameters regular.

\begin{theorem}\label{thm}
If $f$ is an integer polynomial strictly between zero and one on $(0,1)$, then $c_*=\infty$. In all other cases $c_*\le C$ and $c_*$ equals the supremum of zero and the regular $c\in(0,C)$ satisfying the following conditions.
\begin{enumerate}
\item $f$ extends holomorphically to $\Om_c$.
\item On $\Om_c\cap(0,1)$ the extension takes values strictly between zero and one.
\item At either endpoint $0$ or $1$ belonging to $\Om_c$, the Taylor series in $z$ or $1-z$, respectively, has integer coefficients.
\end{enumerate}
Whenever a factory exists, $\rho_*=e^{-c_*}$ for the infimum of uniform exponential tail bases. The criterion takes a supremum and does not assert a bound with a constant prefactor at the supremal exponent.
\end{theorem}

\paragraph{Examples.}
For $c<\min\{L(0),L(1)\}$ neither endpoint belongs to $\Om_c$. As soon as $c$ exceeds that minimum, at least one endpoint belongs to $\Om_c$, provided $c<C$. Thus a constant strictly between zero and one has optimal base $\max(1-a,b)$. More generally every nonintegral polynomial taking values in $(0,1)$ on $[0,1]$ has that same base. For $f(p)=p^{1/k}$, $k\ge2$, the optimal base is also $\max(1-a,b)$, since the derivative at $1$ is nonintegral and $0$ is a branch point. When $0$ is excluded, the domain avoids the nonpositive real axis by the geometry below. The open real section then permits the positive branch. If the minimum equals $C$, the general upper bound already suffices.

\paragraph{Geometry.}
The function $D$ is the relative entropy distance from $x$ to $I$. On $[0,1]$, $G_c(x)\le1$, with equality exactly when $D(x)\ge c$. Indeed, $H(t)+t\log x+(1-t)\log(1-x)$ has maximum zero only at $t=x$. The same assertion at the endpoints follows by inspection. The function $G_c$ is continuous, including at $0,1$ by squeezing with $|z|+|1-z|$ if the endpoint belongs to $S_c$, or by uniform decay otherwise. It increases strictly along vertical half-lines away from the real axis, grows at infinity, and increases strictly outwards on the real rays outside $[0,1]$. Thus $\Om_c$ is bounded, connected and simply connected, with vertical sections symmetric intervals. Its real section is an interval, extended past an endpoint exactly when $c>L(0)$ or $c>L(1)$ there. When both endpoints are included, $I$ straddles $1/2$ and $1/2$ lies strictly inside $S_c$. The domains increase with $c$.

\paragraph{Necessity.}
A tail exponent above $C$ forces finite depth, since any surviving word has maximal probability on $I$ at least $e^{-nC}$. Finite depth means an integer polynomial and positivity on $(0,1)$ for both outcomes. Conversely, such a polynomial and its complement have nonnegative degree-$n$ Bernstein coefficients for large $n$. To see this, factor off all powers of $x,1-x$ and use uniform convergence of the remaining coefficients to grid values of the strictly positive quotients. For $x^j$ the coefficients are $(k)_j/(n)_j$, using falling factorials. The unnormalized coefficients are integers by expanding with $1=x+(1-x)$, so a finite tree exists.

For $c<c_*$ choose a tree with tail $O(e^{-cn})$. A term at depth $n$ for one output and type $x=k/n$ has multiplicity at most $\min\{\binom nk,B e^{n(L(x)-c)}\}$, by the tail at $n-1$. To obtain the exact restriction $x\in S_c$ for all sufficiently large $n$, choose the tree with exponent strictly larger than $c$. Thus the stopping series converges normally on $\Om_c$ by the bound $B'(n+1)G_c(z)^n$. The two series sum to one by analytic continuation and are both positive at real interior points. If $0\in\Om_c$ then $\min S_c>0$, so any fixed Taylor coefficient there receives contributions from only finitely many words. The other endpoint is symmetric.

\section{Constructing real coefficients}
Suppose the three conditions hold for a regular $F<C$. We construct a tree with exponent at least $c$, for any regular $0<c<F$ sufficiently close to $F$. Choose regular $c<u<d<F$ so that none of $L(0),L(1)$ lies in $[c,F]$. In the arguments involving an included endpoint, we give details at zero and use reflection at one.

\begin{lemma}\label{contour}
There is a conjugation-symmetric rectifiable Jordan contour $\Gamma$ with its closed interior in $\Om_F$, surrounding
$J=\{x\in[0,1]:D(x)\le d\}$, avoiding $0,1$ on its boundary, such that $G_d(w)>1$ on the nonreal part. Each crossing on $(0,1)$ has $D(w)>d$, and each crossing outside $[0,1]$ has $G_d(w)>1$.
\end{lemma}
\begin{proof}
Where $G_d(z)=1$ off $[0,1]$ we have $G_F(z)<1$. Otherwise a maximizing $t\in S_F$ must have $w_d(t)=w_F(t)=H(t)$ and $D(t)\ge F$. Near that $t$, $w_d=H$ and the constraint $L\ge d$ is inactive. This forces $t=|z|/(|z|+|1-z|)$, giving $G_d(z)>1$. This argument also excludes an endpoint maximizer by the infinite one-sided slope of entropy.
Choose real crossings slightly beyond the ends of $J$ inside $\Om_F$, except at an included endpoint where we go slightly beyond the outer real root of $G_d=1$ along the exterior ray. Between the crossings the upper boundary height of $\Om_F$ is continuous and strictly above the height where $G_d=1$, taking the latter height as zero where $G_d(x)\ge1$. This follows from strict vertical increase and the preceding argument. Choose a positive piecewise linear graph strictly between the heights, use vertical end segments to the real crossings and reflect. This gives the contour.
\end{proof}

Choose a measurable maximizer $t=t(w)$ for $G_d(w)$, the least one in case of ties. At a crossing in $(0,1)$ the maximizer is uniquely $w$. For $N=n+1$, $j=\lfloor Nt(w)\rfloor$, put
\[
 R_N(z,w)=\frac{1-(z/w)^j((1-z)/(1-w))^{N-j}}{w-z},
 \qquad
 A_n(z)=\frac{1}{2\pi i}\int_\Gamma f(w)R_N(z,w)\dd w .
\]
These are polynomials in $z$ of degree at most $n$. Write $a_{n,k}$ for the normalized Bernstein coefficients of $A_n$, which are real by symmetry. Use the elevation operator
\[
 (Ea_{n-1})_k=(1-x)a_{n-1,k}+x a_{n-1,k-1},\qquad x=k/n,
\]
with zero-weight terms omitted.

\begin{lemma}\label{central}
On any closed interval $K\subseteq[0,1]$ containing $J$ in its relative interior and lying strictly between the crossings, the following estimates hold uniformly for $x=k/n\in K$.
\begin{align}
 |a_{n,k}-(Ea_{n-1})_k|
 &\le B(n+1)e^{-n[(d-D(x))_++\eta]},\label{defect}\\
 a_{n,k}&=f(x)+n^{-1}g(x)+O(n^{-2})\label{expansion}
\end{align}
for some $\eta>0$ and a smooth function $g$ on a neighborhood of $K$. If $\alpha=\min S_d>0$, then for $k<\lfloor(n+1)\alpha\rfloor$,
\[
 \binom nk a_{n,k}
 =\sum_{\ell=0}^k [z^\ell]f(z)\binom{n-\ell}{k-\ell}\in\mathbb Z .
\]
If $\beta=\max S_d<1$, the reflected formula with $k$ replaced by $n-k$ and $f(z)$ replaced by $f(1-z)$ gives the same raw coefficient when $n-k<\lfloor(n+1)(1-\beta)\rfloor$.
\end{lemma}
\begin{proof}
In passing from $R_n$ to $R_{n+1}$ the exponent $j$ increases by zero or one. Subtraction cancels the denominator, leaving a single multiple of $z^h(1-z)^{n-h}$ where $h=\lfloor n t(w)\rfloor$. Indeed, the two possible new factors are $z/w$ and $(1-z)/(1-w)$, and subtracting either from one gives $(w-z)/w$ or $-(w-z)/(1-w)$, respectively. The multiplier has absolute value at most $B|w|^{-h}|1-w|^{h-n}$. For $h/n\in K$ the maximizing $t$ stays away from the real crossings in $(0,1)$ in the sense that $w$ cannot approach those crossings, by uniqueness there. Hence $\log G_d(w)$ has a strict positive lower bound for these terms. By uniform continuity we can replace $t$ by $h/n$ in $w_d$ with error $o(1)$, absorbed by the strict margin. Using $\binom nh\ge e^{nH(h/n)}/(n+1)$ proves \eqref{defect}. The formula for low indices follows by matching the Taylor expansion at zero through degree $\lfloor(n+1)\alpha\rfloor-1$ and converting monomials to Bernstein form. At one the reflected argument uses $N-j\ge \lfloor N(1-\beta)\rfloor$.

Here are details of \eqref{expansion}, needed to ensure positivity. Write $b_k$ for the normalized coefficient of $R_N(\cdot,w)$ in degree $n=N-1$. Multiplication by $w-z$ gives
\[
 w(1-y)b_i-(1-w)y b_{i-1}=1\qquad(y=i/N,\ i\ne j).
\]
There are two formal solutions obtained by starting from the left or right endpoint and ignoring the exception. The actual $b_k$ is the left solution for $k<j$ and the right one otherwise. Their difference in absolute value is
\[
 \frac{1}{\binom nk |w|^{k+1}|1-w|^{N-k}}.
\]
Indeed, homogenizing with variables $z$ and $1-z$ gives the left solution times $\binom nk$ as
$\sum_{i=0}^k\binom Ni ((1-w)/w)^{k-i}/w$ and the right one as the negative of the remaining sum up to $N$.

Let $r=|w|/(|w|+|1-w|)$. Use the left solution when $k/n\le r$ and the right solution otherwise. A change from the actual branch gives exponentially small error on $K$. To prove this, any limit of points of disagreement has $x$ between $t$ and $r$, where $t$ is a maximizer at the limiting $w$. At an interior real crossing $t=r=w$ is outside $K$. Elsewhere
$H(s)+s\log|w|+(1-s)\log|1-w|$ is positive at $t$ and maximized at $r$. Concavity and compactness now imply a uniform positive lower bound at every point of disagreement for large $n$. The displayed difference proves the claim.

On the selected branch the propagation multipliers have modulus at most one. For the left branch these are $|(1-w)i/(w(N-i))|$ for $i\le k$, and for the right branch their reciprocals for $i\ge k+1$. The divisors $w(1-y)$ and $(1-w)y$, respectively, are bounded away from zero. Along each propagation path the distance $|w-y|$ is also uniformly positive for large $n$. Indeed, a real crossing inside $(0,1)$ has $r=w$ separated from $K$, so the chosen path stops short of it. The other real crossings are exterior.

For completeness, an approximate solution on these paths has the form
$B_n(v)=b_0^*(v)+b_1^*(v)/n+b_2^*(v)/n^2$, depending on $w$. Substitute it in
\[
 w(1-y)B_n(y+y/n)-(1-w)yB_n(y-(1-y)/n)=1 .
\]
At order zero take $b_0^*(y)=1/(w-y)$. At each of orders one and two divide the negative residual coefficient from the previous terms by $w-y$ to get $b_i^*(y)$. These rational functions and all needed derivatives are uniformly bounded along the paths. Taylor's formula gives residual $O(n^{-3})$, including the initial equation with a zero multiplier. Propagation over at most $N$ steps gives $O(n^{-2})$ error. Integration yields \eqref{expansion} by Cauchy's formula, with $g$ the integral of $f(w)b_1^*(x)$ against $\dd w/(2\pi i)$.
\end{proof}

\section{From contour coefficients to stopping words}
Choose a smooth cutoff $\chi$ supported in $K$ and equal to one on a relative neighborhood of $J$, where $K$ has room on each side that does not touch an included endpoint. On the other side of each transition use the constant $1/2$. Replace $a_{n,k}$ by
\[
 b_{n,k}=\chi(x)a_{n,k}+(1-\chi(x))/2.
\]
Thus $b_{n,k}=f_0(x)+g_0(x)/n+O(n^{-2})$ uniformly, with smooth $f_0,g_0$, and $0<f_0<1$ except possibly at an included endpoint. The global elevation defect is $O(n^{-2})$ by Taylor expansion, since the two preceding grid points have weighted mean $x$. On $\{D\le u\}$ the stronger estimate \eqref{defect} holds.

Choose $0<\eps<u-c$ and a smooth $\psi$ with
$(s-\eps)_+\le\psi(s)\le s_+$, vanishing on $s\le0$ and positive on $s>0$. One can integrate a smooth transition from zero to one. Define
\[
 h(x)=\psi(u-D(x)),\qquad e_n(x)=n^{-1/2}e^{-nh(x)}.
\]
Choose $\eps$ small enough and $\psi(s)=s-\kappa$ for $s\ge\eps$, $0\le\kappa\le\eps$. Then $h$ is smooth near its zero set with vanishing second derivative there. It has a uniform upper bound on its second derivative on the smooth pieces of $(0,1)$, with continuous first derivative at the interior joins. Indeed near an excluded endpoint $h=0$ and near an included one $h''=-D''\le0$. We claim
\[
 (Ee_{n-1})_k-e_n(x)\ \ge\ \frac{e_n(x)}{4n}
 \qquad\text{for all large }n. \tag{3}
\]
Indeed, if $Y$ denotes the preceding grid point sampled with elevation weights then $\E Y=x$ and $\operatorname{Var}Y=x(1-x)/(n-1)^2$. Jensen's inequality and the Taylor upper estimate with a local upper bound $M$ for the second derivative give
\[
 \frac{\E e_{n-1}(Y)}{e_n(x)}
 \ge\sqrt{n/(n-1)}\exp\left(h(x)-\frac{M}{8(n-1)}\right).
\]
Near the zero set take $M\le1$. Away from it use a fixed global bound and the positive minimum of $h$ there. At $x=0,1$ the parent is deterministic so the same estimate holds without the variance error. The claim follows, including when $h$ has no zeros. On $\{D\le u\}$ the right side of (3) dominates \eqref{defect} because $d>u$, and elsewhere it dominates $O(n^{-2})$. Thus both $b_{n,k}-e_n(x)$ and $1-b_{n,k}-e_n(x)$ dominate their respective elevations.

\paragraph{An included endpoint.}
If $0\in\Om_F$, put $\alpha_v=\min S_v$ for $v=u,d$. Concavity and the strict increase of $L$ up to its maximum give $0<\alpha_u<\alpha_d$. Choose $\gamma$ strictly between these, close enough to $\alpha_u$ that $D(\gamma)<u$. This is possible because $D(\alpha_u)=u-H(\alpha_u)<u$. Replace $e_n(x)$ by zero for $x\le\gamma$. The two elevation inequalities persist. If $x\le\gamma$, the center agrees exactly with its elevation by the low-index identity for both rows, so the claim holds. If $x>\gamma$ and a parent has been changed, the same identity holds near $\gamma$. Only the parent of index $k-1$ can have been changed. The remaining term alone suffices, since for $x=\gamma+O(n^{-1})$ the ratio
\[
 \frac{(1-x)e_{n-1}(k/(n-1))}{e_n(x)}
 \ \longrightarrow\ (1-\gamma)\exp\{h(\gamma)-\gamma h'(\gamma)\}.
\]
Here we choose $\psi$ to equal $s-\kappa$ for $s\ge\eps$ with $0\le\kappa\le\eps$, by the indicated construction, and take $\eps$ sufficiently small after fixing $\gamma$. The logarithm of this limit is
$u-\kappa-L(\gamma)+\gamma L'(\gamma)$, using $H(x)-xH'(x)=-\log(1-x)$. As $\gamma$ approaches $\alpha_u$ from above and $\eps\to0$ this tends to $\alpha_u L'(\alpha_u)>0$. This proves the assertion with these choices.

If $1$ is included apply exactly this construction in the reflected coordinate $1-x$, using the reflected coefficient identity. When both ends are included the two modified strips are disjoint, with their inner boundaries strictly on opposite sides of $1/2$. Choose $\eps$ small enough for both transitions.

The modified lower coefficients for both outcomes are nonnegative and their sum is at most one for all large $n$. Away from included endpoints this follows by compactness. Near zero in the included case the Taylor identity gives the normalized coefficient of $f$ as $\sum_{\ell\le k} f_\ell(k)_\ell/(n)_\ell$. If the first nonzero Taylor coefficient is $f_s$, then $f_s>0$. Terms with $k<s$ give zero, and for $k\ge s$ the absolute tail after factoring out $(k)_s/(n)_s$ is bounded by $\sum_{\ell>s}|f_\ell|(k/n)^{\ell-s}$, smaller than $f_s$ for $k/n$ sufficiently small. The same argument applies to $1-f$ and, by reflection, near an included right endpoint.

\paragraph{Rounding.}
Call the resulting widths $\tilde e_{n,k}$. For all sufficiently large $n$ prescribe the cumulative numbers of words of weight $k$ decided for the two outcomes as
\[
 \left\lfloor\binom nk(b_{n,k}-\tilde e_{n,k})\right\rfloor,\qquad
 \left\lfloor\binom nk(1-b_{n,k}-\tilde e_{n,k})\right\rfloor.
\]
Before the starting level decide nothing. In unnormalized counts, elevation adds the two parent counts. Taking floors preserves the inequalities since $\lfloor v+w\rfloor\ge\lfloor v\rfloor+\lfloor w\rfloor$. Thus each stage can label enough undecided words to reach the counts. The two counts never overfill a type. In the modified strip their sum is exactly $\binom nk$ by integrality.

For $p\in I$ the tail contribution per type from the real widths is at most $2n^{-1/2}\exp[-n(h(x)+D(x))]$, with $h+D\ge u-\eps>c$. Rounding costs at most $2e^{-nL(x)}$ per type outside any modified strip. On this region $L(x)\ge c$ by concavity, since each strip boundary has $L>u$ and each unmodified endpoint has $L>c$. If neither endpoint was included then both endpoint values of $L$ exceed $c$. Consequently the uniform tail is $O((n+1)e^{-nc})$. Finally the Bernstein averages of $b_{n,k}$ converge to $f$ on $I$ by \eqref{expansion} and ordinary Bernstein approximation applied to $f_0$. This proves exactness and completes the proof of Theorem~\ref{thm}.

\paragraph{Scope.}
This proof concerns existence of deterministic trees with unrestricted memory. A computable implementation would require effective access to the input analytic data and care in taking floors. The model here counts biased bits alone and supplies no free fair bits. The extension test and integer conditions can change if external randomness is available.

\paragraph{Disclosure.} OpenAI ChatGPT and Codex assisted with the mathematical development, writing and review. The text is primarily AI-generated. The author has checked and understood the statements and results. Independent review of the proofs is pending.

\end{document}